\documentclass[a4paper,11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,hmargin=22mm,top=21mm,bottom=23mm,
            includeheadfoot,headheight=13pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{microtype}
\allowdisplaybreaks[1]
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Pelczynski's property (V*), weak sequential completeness, and copies of c0 in Lipschitz-free spaces},
  pdfauthor={Samir Hamad},
  pdfsubject={Functional analysis},
  pdflang={en},
  bookmarksnumbered=true}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\proofstep}[1]{\par\addvspace{.6\baselineskip}%
  \noindent\textit{#1.}\enspace\ignorespaces}

\title[Property $(V^*)$ and weak sequential completeness]
{Pe{\l}czy\'nski's property \((V^*)\), weak sequential completeness,
and copies of \(c_0\) in Lipschitz-free spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 10, 2026}

\begin{document}
\begin{abstract}
For every Banach space, Pe{\l}czy\'nski's property \((V^*)\) implies weak
sequential completeness, which in turn excludes isomorphic copies of
\(c_0\). We show that neither implication is reversible even for
Lipschitz-free spaces over compact metric spaces. This answers Question~1
of Aliaga, Perneck\'a and Quero. For the first example, we prove that
\(\F(E)\) contains no copy of \(c_0\) whenever the dual of the
Banach space \(E\) contains no copy of \(\ell_1\). We apply this criterion
to a compact cube in James space whose free space fails to be weakly
sequentially complete. For the second example, we construct a compact
extension of a box in \(\ell_1\) whose free space is weakly sequentially
complete but fails property \((V^*)\). In this space a sequence
isometrically equivalent to the unit vector basis of \(\ell_1\)
forms a \((V^*)\)-set. We also realize the two counterexamples using
two different compatible metrics on the Cantor set.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:intro}
For a Banach space \(X\), the following implications are classical
\cite[\S\,1, Question~1 and the paragraph following it]{APQ}.
\begin{equation}\label{eq:chain}
 \underbrace{X\text{ has property }(V^*)}_{\mathrm{(i)}}
 \ \Longrightarrow\
 \underbrace{X\text{ is weakly sequentially complete}}_{\mathrm{(ii)}}
 \ \Longrightarrow\
 \underbrace{c_0\not\hookrightarrow X}_{\mathrm{(iii)}} .
\end{equation}
Here \(Y\hookrightarrow X\) means that \(X\) contains a closed subspace
linearly isomorphic to \(Y\). James space \cite{J} shows that
\(\mathrm{(iii)}\) need not imply \(\mathrm{(ii)}\). The first
Bourgain--Delbaen space \cite{BD} witnesses the failure of
\(\mathrm{(ii)}\Rightarrow\mathrm{(i)}\), as observed by Saab and
Saab \cite[Remark~A and Proposition~7]{SS}. Aliaga, Perneck\'a and
Quero asked whether any two of these properties are equivalent when
\(X\) is a Lipschitz-free
space \cite[Question~1]{APQ}. We show that both converses fail even
for \(X=\F(M)\) with \(M\) compact. Theorem~\ref{thm:example} shows that
excluding \(c_0\) does not imply weak sequential completeness, and
Theorem~\ref{thm:second} shows that weak sequential completeness does
not imply property \((V^*)\).

\subsection{Definitions and the classical implications}
All spaces in this paper are real. A series \(\sum_j x_j^*\) in \(X^*\)
is \emph{weakly unconditionally Cauchy} (WUC) if
\(\sum_j|x^{**}(x_j^*)|<\infty\) for every \(x^{**}\in X^{**}\).
Equivalently, by uniform boundedness and the choice of signs,
\begin{equation}\label{eq:signed}
 \sup_{N\ge1,\,\varepsilon_j=\pm1}
     \left\|\sum_{j=1}^N\varepsilon_j x_j^*\right\|
 =\sup_{x\in B_X}\sum_{j=1}^\infty|x_j^*(x)|<\infty .
\end{equation}
A bounded set \(\Gamma\subset X\) is a \emph{\((V^*)\)-set in \(X\)}
if \(\sup_{x\in\Gamma}|x_j^*(x)|\to0\) for every WUC series
\(\sum_j x_j^*\) in \(X^*\). The space \(X\) has Pe{\l}czy\'nski's
\emph{property \((V^*)\)} if every such set is relatively weakly compact
\cite{Pel,APQ}.

Recall that \(X\) is \emph{weakly sequentially complete} (WSC) if every
weakly Cauchy sequence in \(X\) converges weakly to a point of \(X\).
To see the first implication in \eqref{eq:chain}, let \((x_n)\) be weakly
Cauchy in \(X\). Each WUC series in \(X^*\) gives a bounded operator
\(T:X\to\ell_1\), \(Tx=(x_j^*(x))_j\), by \eqref{eq:signed}.
The weakly Cauchy sequence \((Tx_n)\) is norm Cauchy by the Schur
property of \(\ell_1\). Indeed, differences of two subsequences are
weakly null and hence norm null. The coordinates tend to zero uniformly
on the norm closure of \(\{Tx_n:n\ge1\}\), by compactness. Thus
\begin{equation}\label{eq:wc-vanish}
 \lim_{j\to\infty}\sup_n|x_j^*(x_n)|=0 .
\end{equation}
If \(X\) has \((V^*)\), the range of \((x_n)\) is relatively weakly
compact. By the Eberlein--\v Smulian theorem, \((x_n)\) has a weakly
convergent subsequence. Since each scalar sequence \((x^*(x_n))_n\)
is Cauchy, the whole sequence has the same weak limit. For the second
implication, WSC passes to closed subspaces by Hahn--Banach. In \(c_0\)
the partial sums of the unit vector basis are weakly Cauchy since
\(c_0^*=\ell_1\), but their coordinatewise limit is the constant
sequence one, which does not belong to \(c_0\).

For a pointed metric space \(S\), the space \(\Lip_0(S)\) consists of
the real Lipschitz functions vanishing at the base point \(0\), with
norm \(\Lip(f)\). The free space \(\F(S)\) is the closed linear span of
the evaluations \(\delta(x)\) in \(\Lip_0(S)^*\). We use
\(\langle f,u\rangle=u(f)\). The map \(x\mapsto\delta(x)\) is an
isometry, \(\delta(0)=0\), and \(\F(S)^*=\Lip_0(S)\) isometrically.
When pairing a function \(f\) with \(u\in\F(S)\), we implicitly subtract
\(f(0)\). Scalar Lipschitz extension identifies \(\F(A)\) isometrically
with a subspace of \(\F(S)\) for \(A\subset S\), using
\(\delta_A(x)\mapsto\delta_S(x)-\delta_S(b)\) if \(b\) is the base point
of \(A\). Every Lipschitz map from \(S\) to a Banach space that sends
\(0\) to \(0\) extends uniquely along \(\delta\) to a bounded linear
operator on \(\F(S)\) of the same norm \cite{GK}. By \eqref{eq:signed},
a series \(\sum_j f_j\) in \(\Lip_0(S)\) is WUC precisely when, for some
\(C<\infty\),
\begin{equation}\label{eq:metric-wuc}
 \sum_j|f_j(x)-f_j(y)|\le C d(x,y)\qquad(x,y\in S).
\end{equation}

\subsection{The two counterexamples}
For our first example we equip the classical James space \(J\) with the
equivalent norm
\begin{equation}\label{eq:jamesnorm}
 \|x\|_J=\sup_{\substack{r\ge1\\1\le k_1<\cdots<k_r}}
 \left(|x_{k_1}|^2+\sum_{l=1}^{r-1}|x_{k_{l+1}}-x_{k_l}|^2
                   +|x_{k_r}|^2\right)^{1/2}.
\end{equation}
Thus \(J=\{x\in c_0:\|x\|_J<\infty\}\). Denote its coordinate vectors
by \(e_i\), and use the norm metric and base point \(0\) on
\begin{equation}\label{eq:cube}
 K=\left\{\sum_{i=1}^\infty 2^{-i}t_i e_i:\ 0\le t_i\le1\right\}
 \subset J .
\end{equation}

\begin{mainthm}\label{thm:example}
The set \(K\) is compact. The space \(\F(K)\) contains no isomorphic
copy of \(c_0\) and contains a weakly Cauchy sequence \((\mu_n)_{n\ge1}\)
with no weak limit. Set \(\mu_0=0\). For every \(m\ge1\) and integers
\(0\le p_1<q_1\le p_2<q_2\le\cdots\le p_m<q_m\), one has
\begin{equation}\label{eq:exact}
 \left\|\sum_{j=1}^m(-1)^j(\mu_{q_j}-\mu_{p_j})\right\|=\sqrt{4m-2}.
\end{equation}
\end{mainthm}

The second example separates weak sequential completeness from
property \((V^*)\). Write
\begin{equation}\label{eq:box}
 Q=\{x\in\ell_1:0\le x_i\le 2^{-i}\text{ for every }i\}.
\end{equation}
The bound \(\sum_{i>m}x_i\le 2^{-m}\) shows that \(Q\) is compact
and that the norm and product topologies on it agree.

\newpage
\begin{mainthm}\label{thm:second}
There is a compact metric space \(M\) containing \(Q\) isometrically
such that \(\F(M)\) is weakly sequentially complete and fails
property \((V^*)\). More precisely, \(\F(Q)\) is weakly sequentially
complete, \(\F(M)/\F(Q)\) has the Schur property, and there is a sequence
\((\nu_i)\subset\F(Q)\) isometrically equivalent to the unit vector
basis of \(\ell_1\) such that, for every \(n\ge1\) and every Lipschitz
map \(F=(F_i)_{i=1}^n:M\to\ell_1^n\),
\begin{equation}\label{eq:diag}
 \left(\sum_{i=1}^n|\langle F_i,\nu_i\rangle|^2\right)^{1/2}
 \le 2\Lip(F).
\end{equation}
In particular, \(\{\nu_i:i\ge1\}\) is a \((V^*)\)-set in \(\F(M)\)
which is not relatively weakly compact.
\end{mainthm}

The ambient space matters in Theorem~\ref{thm:second}. On \(Q\) the
coordinate functions \(k_i(x)=x_i\) form a WUC series with
\(\langle k_i,\nu_i\rangle=1\). On \(M\), for any \(N\) distinct
indices \(i_1,\dots,i_N\) and tests \(f_k\in\Lip_0(M)\) with
\(\langle f_k,\nu_{i_k}\rangle=1\), the maximum of
\(\|\sum_{k=1}^N\epsilon_k f_k\|_{\Lip}\) over signs
\(\epsilon_k=\pm1\) is at least \(\sqrt N/2\) by
Corollary~\ref{cor:quant}.
Section~\ref{sec:cantor} gives versions of both examples on compacta
homeomorphic to the Cantor set.

\subsection{Background and strategy}
The lifting theorem of Godefroy and Kalton \cite[Theorem~3.1]{GK}
embeds a separable Banach space into its free space. Bargetz,
K\k{a}kol and Sobota used this construction in connection with weak
sequential completeness and considered James space explicitly
\cite[Proposition~5.23 and Corollary~5.24]{BKS}. In Theorem~\ref{thm:example}
a lifting into \(\F(K)\) transports the weakly Cauchy sequence from \(J\).
To exclude \(c_0\) from the entire free space we prove
\begin{equation}\label{eq:intro-criterion}
 \ell_1\not\hookrightarrow E^*\quad\Longrightarrow\quad
 c_0\not\hookrightarrow\F(E)
\end{equation}
for every real Banach space \(E\).
By compact reduction \cite[Theorem~2.11]{ANPP} it suffices to work on
compact convex subsets of \(E\). The hypothesis in
\eqref{eq:intro-criterion} is weaker than superreflexivity of \(E\).

For compact subsets of superreflexive Banach spaces, Kochanek and
Perneck\'a proved property \((V^*)\) \cite[Theorem~9]{KP}.
Jung, Petitjean, Proch\'azka and Quilis proved the same conclusion for
spaces of finite Nagata dimension \cite[Proposition~6.1(ii)]{JPPQ}.
Our arguments use two variants of the product construction in
\cite[\S\,3, proof of Theorem~9]{KP}. In Section~\ref{sec:criterion}
we average transport measures over signs and apply Pisier's stability
theorem for Bochner spaces to signed gradients. Sections~\ref{sec:james}
and~\ref{sec:differences} prove Theorem~\ref{thm:example} and record
further estimates for its sequence. In Section~\ref{sec:box} we control
each coordinate derivative separately to prove WSC over \(Q\).
Sections~\ref{sec:extensions} and~\ref{sec:second} establish
Theorem~\ref{thm:second} by adjoining finite sets at successively smaller
distances from \(Q\). The new points impose \eqref{eq:diag} while
leaving a quotient with the Schur property.

\section{Smooth approximation and transport on segments}
We call \(g:E\to\R\) smooth cylindrical if
\(g=G\circ P\), where \(P:E\to\R^d\) is continuous and linear and
\(G:\R^d\to\R\) is smooth. The following approximation uses finite
norming sets as in the proof of \cite[Lemma~5.2(c)]{CK}.

\begin{lemma}\label{lem:smooth}
Let \(C\) be a compact subset of a real Banach space \(E\), with
\(0\in C\). For \(f\in\Lip_0(C)\) and \(\rho>0\), there is a smooth
cylindrical \(g:E\to\R\) with \(g(0)=0\), \(\Lip(g)\le\Lip(f)\), and
\(\|g-f\|_{\infty,C}<\rho\). If \(C\) is convex, \(Dg:C\to E^*\) is
Lipschitz in norm.
\end{lemma}
\begin{proof}
Put \(L=\Lip(f)\). If \(L=0\), take \(g=0\). Otherwise fix
\(0<r<\rho/(4L)\) and choose a finite \(r\)-net \(S\subset C\)
containing \(0\) and at least two points. For each pair of distinct
points in \(S\), take a norm-one functional attaining the norm of their
difference. These functionals define a contraction
\(P:E\to\ell_\infty^d\) which preserves distances on \(S\).
The data \(Ps\mapsto f(s)\) extend by the McShane formula to a
\(L\)-Lipschitz function \(F\) on \(\ell_\infty^d\). Convolution with a
smooth probability density supported in the \(r\)-ball gives a smooth
function \(F_r\) with \(\Lip(F_r)\le L\) and
\(\|F_r-F\|_\infty\le Lr\). Set \(g=F_r\circ P-F_r(0)\).
The error on \(S\) is at most \(2Lr\), and the Lipschitz bounds give
an error of at most \(4Lr\) on \(C\). When \(C\) is convex, the Hessian
of \(F_r\) is bounded on the compact convex set \(P(C)\). Integrating
on segments there shows that \(Dg\) is Lipschitz on \(C\).
\end{proof}

\begin{lemma}\label{lem:traffic}
Let \(C\subset E\) be compact and convex with \(0\in C\). For each
finitely supported \(w\in\F(C)\) there is a positive Borel measure
\(\sigma_w\) on \(C\) with \(\sigma_w(C)=\|w\|\) and the following
property. Suppose \(h\in\Lip_0(C)\), \(H:C\to[0,\infty)\) is bounded
and Borel measurable, and every segment \(\gamma(t)=(1-t)x+ty\) in
\(C\) satisfies
\[
 |(h\circ\gamma)'(t)|\le H(\gamma(t))\|x-y\|
 \qquad\text{for almost every }t\in[0,1].
\]
Then \(|\langle h,w\rangle|\le\int_C H\,d\sigma_w\).
\end{lemma}
\begin{proof}
Take \(\sigma_0=0\). For \(w\ne0\), let \(S\) consist of its finite
support together with \(0\). In \(\F(S)\) the unit ball is the convex
hull of the molecules \((\delta(y)-\delta(x))/\|y-x\|\) for distinct
\(x,y\in S\). Indeed, this convex hull is closed, and its polar is
exactly the unit ball of \(\Lip_0(S)\). Norm-preserving Lipschitz
extension identifies \(\F(S)\) isometrically with its image in
\(\F(C)\). Hence we may write
\[
 w=\sum_l b_l\big(\delta(y_l)-\delta(x_l)\big),\qquad
 b_l\ge0,\qquad \sum_l b_l\|y_l-x_l\|=\|w\|.
\]
For each \(l\), push Lebesgue measure on \([0,1]\) forward under the
segment from \(x_l\) to \(y_l\), multiply by \(b_l\|y_l-x_l\|\), and
sum the resulting measures. The mass of this sum is \(\|w\|\).
Absolute continuity of \(h\) along each segment gives the stated
inequality upon integration.
\end{proof}

\section{A dual criterion for excluding \texorpdfstring{\(c_0\)}{c0}}\label{sec:criterion}
\begin{theorem}\label{thm:type}
Let \(E\) be a real Banach space such that \(\ell_1\not\hookrightarrow E^*\).
If \(C\subset E\) is compact and convex and \(0\in C\), then
\(c_0\not\hookrightarrow\F(C)\).
\end{theorem}

\begin{proof}
\textit{Lipschitz tests on a copy of \(c_0\).}\enspace
Suppose that \((u_i)\subset\F(C)\) is equivalent to the unit vector basis
of \(c_0\). By a summable perturbation we may take the \(u_i\) to be finitely
supported. Indeed, errors of total norm \(\delta\) change the norm of
\(\sum_i b_i u_i\) by at most \(\delta\max_i|b_i|\), and \(\delta\) may be
chosen smaller than the lower equivalence constant. Fix \(0<a\le B\), with
\(B\ge1\), such that the perturbed sequence satisfies
\[
 a\max_i|b_i|\le\norm{\sum_i b_i u_i}\le B\max_i|b_i|
\]
for every finitely supported sequence \((b_i)\) in \(\R\).

Extend its coordinate functionals by Hahn--Banach to
\(\varphi_i\in\Lip_0(C)\) with \(\Lip(\varphi_i)\le1/a\).
By Arzel\`a--Ascoli a subsequence converges uniformly on \(C\) to some
\(\varphi\). Since each \(u_j\) is finitely supported and
\(\langle\varphi_i,u_j\rangle=\delta_{ij}\), we have
\(\langle\varphi,u_j\rangle=0\) for all \(j\).
Pass to the same subsequence of vectors and functionals, relabel, and set
\(f_i=\varphi_i-\varphi\). Then
\[
 \langle f_i,u_j\rangle=\delta_{ij},\qquad
 \|f_i\|_{\infty,C}\longrightarrow0,\qquad
 \Lip(f_i)\le L:=\max\{1,2/a\}.
\]
By Lemma~\ref{lem:smooth} choose smooth cylindrical \(g_i:E\to\R\) with
\(g_i(0)=0\), \(\Lip(g_i)\le L\),
\(\|g_i-f_i\|_{\infty,C}\le1/i\), and
\(\abs{\langle g_i-f_i,u_i\rangle}\le1/16\). The last condition follows
by taking a sufficiently close approximation on the finite support of \(u_i\).

For each fixed \(j\), \(\langle g_i,u_j\rangle\to0\) since
\(\|g_i\|_{\infty,C}\to0\). On the other hand, for each \(g\in\Lip_0(C)\),
choosing signs in finite partial sums gives
\(\sum_j|\langle g,u_j\rangle|\le B\Lip(g)\). Having chosen
\(i_1<\cdots<i_k\), choose \(i_{k+1}>i_k\) so that
\[
 \sum_{r\le k}\abs{\langle g_{i_{k+1}},u_{i_r}\rangle}\le1/32,\qquad
 \sum_{j\ge i_{k+1}}\abs{\langle g_{i_k},u_j\rangle}\le1/32 .
\]
Passing to this subsequence and relabelling gives
\[
 \langle g_i,u_i\rangle\ge15/16,\qquad
 \sum_{j\ne i}\abs{\langle g_i,u_j\rangle}\le1/16\quad(i\in\N).
\]
For a nonempty finite \(F\subset\N\), scalars \(\alpha_i\ge0\) with
\(\sum_{i\in F}\alpha_i=1\), and \(s\in\{-1,1\}^F\), put
\begin{equation}
 w_{F,s}=\sum_{i\in F}s_i u_i,\qquad
 z_{F,s}=\sum_{i\in F}\alpha_i s_i g_i. \label{eq:block}
\end{equation}
For each \(i\in F\), the \(i\)-th diagonal entry minus the sum of the
absolute values of the off-diagonal entries in its row is at least \(7/8\).
Multiplying these bounds by \(\alpha_i\) and summing gives the middle
inequality in
\begin{equation}
 \|w_{F,s}\|\le B,\qquad
 \langle z_{F,s},w_{F,s}\rangle\ge7/8,\qquad
 \|Dz_{F,s}(x)\|\le L\quad(x\in C). \label{eq:pair}
\end{equation}
Also \(\|z_{F,s}\|_{\infty,C}\le\sup_{i\ge\min F}\|g_i\|_{\infty,C}\).

\proofstep{A common measure for the signed blocks}
The measures in Lemma~\ref{lem:traffic} depend on the vector \(w\).
To compare different blocks we first choose transports for all sign
patterns on an initial interval. We then average over the signs
outside the block under consideration.
Write \([n]=\{1,\ldots,n\}\). For each \(\varepsilon\in\{-1,1\}^{[n]}\)
choose a measure \(\pi_{n,\varepsilon}\) for \(w_{[n],\varepsilon}\)
as in Lemma~\ref{lem:traffic}. Its mass is at most \(B\).
For \(F\subset[n]\), including \(F=\varnothing\), set
\[
 \pi^{(n)}_{F,s}=2^{-(n-|F|)}
    \sum_{\varepsilon|_F=s}\pi_{n,\varepsilon}.
\]
Every \(u_i\) with \(i\in[n]\setminus F\) occurs with both signs equally often.
The corresponding average of the \(w_{[n],\varepsilon}\) is therefore
\(w_{F,s}\), where \(w_{\varnothing}=0\). Thus if \(h\in\Lip_0(C)\) and \(H\ge0\)
is continuous and satisfies the segment derivative bound of
Lemma~\ref{lem:traffic} for \(h\), then
\[
 |\langle h,w_{F,s}\rangle|\le\int_C H\,d\pi^{(n)}_{F,s}.
\]
The positive measures on \(C\) of mass at most \(B\) form a weak-star
compact metrizable set. A common subsequence \(n_j\to\infty\) therefore
gives weak-star limits \(\tau_{F,s}=\lim_j\pi^{(n_j)}_{F,s}\) for all
finite \(F\subset\N\) and all \(s\in\{-1,1\}^F\), since there are only
countably many such pairs. Write \(\sigma=\tau_{\varnothing}\).
In fact \(a\le\sigma(C)\le B\), by applying the bounds for the \(u_i\)
to every full sign sum and testing the averaged measures against the
constant function one. Let \(\E_s\) denote the uniform average over
the signs on \(F\). Then
\begin{equation}
 \E_s\tau_{F,s}=\sigma,\qquad
 |\langle h,w_{F,s}\rangle|\le\int_C H\,d\tau_{F,s}. \label{eq:conditional}
\end{equation}
Indeed, \(\E_s\pi^{(n)}_{F,s}=\pi^{(n)}_{\varnothing}\) once
\(F\subset[n]\), and the integral inequality passes to the limit for
every such pair \((h,H)\) by continuity of \(H\).

\proofstep{Convex blocks of signed gradients}
Equip \(\Omega=\{-1,1\}^{\N}\) with its uniform product probability
\(\mathbb P\), and let \(r_i(\omega)=\omega_i\). In the Bochner space
\(Z=L_2(\mathbb P\otimes\sigma;E^*)\) set
\[
 Y_i(\omega,x)=r_i(\omega)Dg_i(x).
\]
The \(Dg_i\) are norm continuous with compact range on \(C\).
The functions \(Y_i\) thus take values in a common separable subspace
of \(E^*\), namely the closed linear span of
\(\bigcup_iDg_i(C)\). In particular, they are strongly measurable and
\(\|Y_i\|_Z\le L\sqrt B\).
Pisier's stability theorem \cite{Pis}, in the form stated in
\cite[Corollary~II.11(b)]{Bombal}, says that absence of \(\ell_1\)
passes from a Banach space \(X\) to \(L_p(\lambda;X)\) for a finite
measure \(\lambda\) and \(1<p<\infty\). Here \(X=E^*\),
\(p=2\), and \((\mathbb P\otimes\sigma)(\Omega\times C)\le B\).
It follows that \(\ell_1\not\hookrightarrow Z\).
Invariance of \(\mathbb P\) under changes of coordinate signs gives
\[
 \norm{\sum_i b_iY_i}_Z=\norm{\sum_i|b_i|Y_i}_Z
\]
for every finitely supported real sequence \((b_i)\).
Consequently \(0\in\overline{\operatorname{co}}\{Y_i:i\ge N\}\) for
every \(N\). Indeed, if the distance to this hull were \(\delta>0\), then
normalizing the nonnegative coefficients \(|b_i|\) would give
\[
 \delta\sum_{i\ge N}|b_i|
 \le\norm{\sum_{i\ge N}b_iY_i}_Z
 \le L\sqrt B\sum_{i\ge N}|b_i|,
\]
and the tail would span a copy of \(\ell_1\) in \(Z\).
Given \(N\) and \(\xi>0\), choose \(F\subset\{i:i\ge N\}\) finite and
convex coefficients \(\alpha_i\) so that
\(\|\sum_{i\in F}\alpha_iY_i\|_Z<\xi\). Fubini's theorem and the
Cauchy--Schwarz inequality give
\begin{equation}
 \E_s\int_C\|Dz_{F,s}\|\,d\sigma
 \le \sqrt B\,\norm{\sum_{i\in F}\alpha_iY_i}_Z
 \le \sqrt B\,\xi . \label{eq:decouple}
\end{equation}

\proofstep{Choosing a block and its signs}
We use a product of the kind introduced in the proof of
\cite[Theorem~9]{KP}. Let \(G_0=1\) and \(\eta_k=2^{-k-8}\).
We choose successive finite sets \(F_k\) (\(\max F_k<\min F_{k+1}\)),
convex coefficients on \(F_k\), and signs \(s\) on \(F_k\). Write
\(w_k=w_{F_k,s}\), \(z_k=z_{F_k,s}\), \(\tau_k=\tau_{F_k,s}\), and put
\[
 d_k(x)=\|Dz_k(x)\|,\qquad G_k=G_{k-1}(1-d_k/L).
\]
Since \(Dz_k\) is Lipschitz on \(C\) by the derivative estimate in
Lemma~\ref{lem:smooth}, each \(G_k\) is Lipschitz there and takes values
in \([0,1]\). We require
\begin{equation}
 \int_C d_k\,d\sigma\le\eta_k,\quad
 L\int_C(1-G_{k-1})\,d\tau_k\le1/8,\quad
 B\Lip(G_{k-1})\|z_k\|_{\infty,C}\le\eta_k . \label{eq:select}
\end{equation}
Given the previous choices, the elementary inequality
\(1-\prod_j(1-t_j)\le\sum_j t_j\) for \(0\le t_j\le1\) yields
\[
 L\int_C(1-G_{k-1})\,d\sigma
 \le\sum_{j<k}\int_C d_j\,d\sigma\le\sum_{j<k}\eta_j\le1/256 .
\]
Choose \(N\) beyond all preceding blocks with
\(B\Lip(G_{k-1})\sup_{i\ge N}\|g_i\|_{\infty,C}\le\eta_k\).
The last bound in \eqref{eq:select} then holds for every choice on this
tail. Choose \(F_k\) and its coefficients by \eqref{eq:decouple} with
\(\xi=\eta_k/(4\sqrt B)\). For uniform signs on this fixed set, the
expected value of the first integral in \eqref{eq:select} is at most
\(\eta_k/4\). By \eqref{eq:conditional}, the expected value of
\(L\int_C(1-G_{k-1})\,d\tau_{F_k,s}\) is at most \(1/256\). Markov's
inequality bounds the respective failure probabilities by \(1/4\) and
\(1/32\). The integral against \(\sigma\) involves the gradient of
the current block. In the integral against \(\tau_{F_k,s}\), the
integrand \(1-G_{k-1}\) was fixed before choosing this block, so its
average is computed using \(\E_s\tau_{F_k,s}=\sigma\).
The union of the two failure events has probability at most
\(1/4+1/32<1\). One choice of signs therefore gives all three bounds
in \eqref{eq:select}.

\proofstep{A contradiction by averaging the pairings}
Set \(h_k=G_{k-1}z_k\) on \(C\). The one-dimensional product rule
along each segment gives the continuous derivative majorant
\[
 H=L(1-G_{k-1})+\Lip(G_{k-1})\|z_k\|_{\infty,C}
\]
in Lemma~\ref{lem:traffic} for \((1-G_{k-1})z_k\).
Since \(\tau_k(C)\le B\), \eqref{eq:conditional}, \eqref{eq:pair},
and \eqref{eq:select} give
\begin{equation}
 \langle h_k,w_k\rangle\ge7/8-1/8-\eta_k>1/2. \label{eq:detect}
\end{equation}
For every \(x\in C\),
\begin{equation}
 \sum_{k=1}^mG_{k-1}(x)d_k(x)=L(1-G_m(x))\le L. \label{eq:telescope}
\end{equation}
On a segment \(\gamma\) from \(x\) to \(y\), the functions
\(G_{k-1}\circ\gamma\) are real Lipschitz functions. The product rule,
\eqref{eq:telescope}, and \eqref{eq:select} yield almost everywhere
\[
 \begin{aligned}
 \sum_{k=1}^m|(h_k\circ\gamma)'|
 &\le\|x-y\|\sum_{k=1}^m
   \bigl[(G_{k-1}d_k)\circ\gamma+
            \Lip(G_{k-1})\|z_k\|_{\infty,C}\bigr]\\
 &\le(L+1)\|x-y\|.
 \end{aligned}
\]
Thus \(\Lip(\sum_{k=1}^m\theta_kh_k)\le L+1\) for every choice of
signs \(\theta_k\). The disjointness of the \(F_k\) gives
\(\|\sum_{k=1}^m\theta_kw_k\|\le B\) for the same signs.
Averaging the pairing over fresh independent uniform signs leaves
only its diagonal terms, since \(\E_\theta(\theta_j\theta_k)=0\)
for \(j\ne k\) and \(\theta_k^2=1\). Using
\eqref{eq:detect}, we obtain
\begin{equation}
 \frac m2<\sum_{k=1}^m\langle h_k,w_k\rangle
 =\E_\theta\left\langle\sum_{k=1}^m\theta_kh_k,
                         \sum_{k=1}^m\theta_kw_k\right\rangle
 \le(L+1)B. \label{eq:trace}
\end{equation}
This is impossible for arbitrarily large \(m\).
\end{proof}

To see why small function values alone do not suffice, consider
the coordinate functions \(g_i(x)=x_i\) on \(c_0\) and the compact box
\(C=\{(2^{-i}t_i)_i:0\le t_i\le1\}\subset c_0\).
Although \(\|g_i\|_{\infty,C}=2^{-i}\), we have
\(\|\sum_{i\in F}\alpha_i s_iDg_i(x)\|_{\ell_1}=1\) for all \(x\),
all signs, and all convex coefficients. For any probability measure
\(\sigma\) on \(C\) it follows that
\(\E_s\int_C\|Dz_{F,s}\|\,d\sigma=1\).
Hence the left-hand side of \eqref{eq:decouple} cannot be made
arbitrarily small in this example.

\begin{corollary}\label{cor:ambient}
Let \(E\) be a real Banach space. If \(\ell_1\not\hookrightarrow E^*\),
then \(c_0\not\hookrightarrow\F(E)\).
In particular, \(c_0\not\hookrightarrow\F(A)\) for every pointed subset
\(A\subset E\) with the induced metric.
\end{corollary}
\begin{proof}
First consider a compact \(A\subset E\). The set
\(C=\overline{\operatorname{co}}(A\cup\{0\})\) is compact. Indeed,
for every \(r>0\) the convex hull of a finite \(r\)-net in \(A\cup\{0\}\)
is compact and has Hausdorff distance at most \(r\) from \(C\).
Thus \(C\) is totally bounded and is complete since it is closed in \(E\).
The canonical isometric embedding of
\(\F(A)\) into \(\F(C)\) gives \(c_0\not\hookrightarrow\F(A)\).
Now suppose \(X\subset\F(E)\) is a closed subspace isomorphic to \(c_0\).
Every closed subspace of \(c_0\) has separable dual, by Hahn--Banach
and the separability of \(c_0^*=\ell_1\). Hence \(X\) contains no
copy of \(\ell_1\), whose dual is nonseparable. Since \(E\) is
complete, \cite[Theorem~2.11]{ANPP} would embed \(X\) isomorphically
into \(\F(A)\) for some compact \(A\subset E\), contradicting the
compact case. For an arbitrary pointed \(A\subset E\),
use the canonical isometric embedding of \(\F(A)\) into \(\F(E)\).
\end{proof}
\section{The James space, the cube, and the weakly Cauchy sequence}\label{sec:james}

\subsection{The norm and the dual space}
The norm in \eqref{eq:jamesnorm} is equivalent to the cyclic norm used by James.
In the cyclic formula of James \cite[p.~175, eq.~(1)]{J}, the term
\(\abs{x_{k_r}-x_{k_1}}^2\) replaces the two endpoint terms.
Given a fixed list of indices in \eqref{eq:jamesnorm}, append an index
\(N>k_r\) in the cyclic formula and let \(N\to\infty\). Since
\(x_N\to0\), our norm is bounded above by the cyclic norm.
Conversely,
\(
 \abs{x_{k_r}-x_{k_1}}^2\le 2\abs{x_{k_r}}^2+2\abs{x_{k_1}}^2,
\)
so the cyclic norm is at most \(\sqrt2\) times our norm.

As recorded by James, the coordinate vectors \((e_i)\) form a shrinking
Schauder basis and the canonical image of \(J\) has codimension
one in \(J^{**}\) \cite[pp.~174--177, Theorem and Example, in particular
p.~176 following eq.~(3)]{J}. Both assertions are invariant under
equivalent renormings. Thus \(J\) and \(J^{**}\) are separable.
If \(J^*\) contained a closed subspace \(Y\) isomorphic to \(\ell_1\),
the Hahn--Banach theorem would give a continuous linear surjection from
\(J^{**}\) onto \(Y^*\simeq\ell_\infty\). The image of a separable
space under a continuous map is separable. Consequently
\(\ell_1\not\hookrightarrow J^*\).

\subsection{A weakly Cauchy sequence in the James space}\label{sec:sn}
Write \(s_n=\sum_{i=1}^n e_i\). Each \(s_n\) and each \(e_i\) has norm
\(\sqrt2\). Indeed, its coordinates equal one on a single interval and
vanish elsewhere. The only nonzero increments in \eqref{eq:jamesnorm}
are a rise from zero to one and a fall from one to zero. Selecting a
single index in the interval attains both contributions.
For every coordinate functional \(e_i^*\), the scalar \(e_i^*(s_n)\)
is eventually one. Since the basis is shrinking, the linear span of the
\(e_i^*\) is norm dense in \(J^*\). Given \(x^*\in J^*\), choose
\(y^*\) in this span with \(\|x^*-y^*\|<\varepsilon\). For all
sufficiently large \(n,k\), we have \(y^*(s_n-s_k)=0\) and hence
\[
 |x^*(s_n)-x^*(s_k)|\le 2\sqrt2\,\varepsilon .
\]
Thus \((s_n)\) is weakly Cauchy. A weak limit would have every
coordinate equal to one, whereas every element of \(J\) tends to zero.

Since \(\sum_i2^{-i}\norm{e_i}_J<\infty\), the series in \eqref{eq:cube}
converges uniformly for \(t\in[0,1]^{\N}\). Hence the map
\(t\mapsto\sum_i2^{-i}t_i e_i\) is continuous for the product topology.
Its image \(K\) is compact and convex and contains zero. It follows from
\(\ell_1\not\hookrightarrow J^*\) and Theorem~\ref{thm:type} that
\(c_0\not\hookrightarrow\F(K)\).

\subsection{An isometric lifting into the free space}
The cube construction of Godefroy and Kalton
\cite[pp.~128--129, Theorem~3.1, eqs.~(3.1)--(3.2)]{GK} and of
Godefroy and Ozawa \cite[\S\,3, Theorem~4 and its proof]{GO}
gives an explicit linear isometry \(R:J\to\F(K)\). Put \(r_i=2^{-i}\),
\(x(t)=\sum_jr_jt_j e_j\), and \(x_{-i}(t)=\sum_{j\ne i}r_jt_j e_j\).
Use product Lebesgue probability measure on each parameter cube. Define
\begin{equation}
 R e_i=\frac1{r_i}\int
 \big[\delta(x_{-i}(t)+r_ie_i)-\delta(x_{-i}(t))\big]\,dt_{-i}.
 \label{eq:lift}
\end{equation}
The integrand is continuous on a compact metrizable space and hence is
Bochner integrable. Extend \(R\) linearly to the span of the \(e_i\).
For \(a=\sum_{i=1}^n a_i e_i\) and any smooth cylindrical function \(g\)
as in Lemma~\ref{lem:smooth}, the fundamental theorem of calculus in
coordinate \(i\) gives, with the remaining parameters held fixed,
\[
 \frac{g(x_{-i}(t)+r_i e_i)-g(x_{-i}(t))}{r_i}
   = \int_0^1 Dg(x_{-i}(t)+v r_i e_i)[e_i]\,dv .
\]
Integrating the remaining coordinates and summing with the
coefficients \(a_i\), Fubini's theorem gives
\[
 \langle g,Ra\rangle=\int Dg(x(t))[a]\,dt .
\]
If \(\Lip(g)\le1\), the absolute value of this integral is at most
\(\norm{a}_J\). By Lemma~\ref{lem:smooth}, every
\(f\in B_{\Lip_0(K)}\) is a uniform limit on \(K\) of such functions.
For the finitely many terms of \(Ra\), uniform convergence allows
passage to the limit under the integrals in \eqref{eq:lift}.
Consequently \(\norm{Ra}\le\norm{a}_J\). The barycenter map
\(\beta:\F(K)\to J\) linearizing the inclusion \(K\hookrightarrow J\)
has norm at most one and satisfies \(\beta R e_i=e_i\).
It follows that \(R\) is an isometry on the span of the \(e_i\), and hence
extends to a linear isometry on \(J\) with \(\beta R=\mathrm{Id}_J\).
In particular \(R\beta\) is a contractive projection of \(\F(K)\)
onto \(R(J)\).

Let \(\mu_n=R s_n\). For every \(f\in\Lip_0(K)\), the sequence
\(\langle f,\mu_n\rangle=(R^*f)(s_n)\) is Cauchy.
A weak limit \(\mu\in\F(K)\) would imply that
\(s_n=\beta\mu_n\rightharpoonup\beta\mu\) in \(J\), contradicting
Section~\ref{sec:sn}.
There is also an exact distance to the original space. For
\(f\in\F(K)^*\) set \(u^{**}(f)=\lim_n\langle f,\mu_n\rangle\).
The estimate \(\sup_n\|\mu_n\|=\sqrt2\) makes \(u^{**}\) a bounded
linear functional on \(\F(K)^*\). It is the weak-* limit of the
canonical images of \(\mu_n\). We identify \(\F(K)\) with its
canonical image in the bidual. We have
\(\norm{u^{**}}\le\sqrt2\), and \eqref{eq:jamesnorm} gives
\(\norm{e_i^*}_{J^*}=1/\sqrt2\), with equality attained at
\(e_i/\sqrt2\). Testing against \(\sqrt2\,\beta^*e_i^*\) in the dual unit
ball gives, for every \(u\in\F(K)\),
\[
 \norm{u^{**}-u}\ge\sqrt2\,\abs{1-(\beta u)_i}
        \longrightarrow\sqrt2 \qquad (i\to\infty).
\]
Conversely, taking \(u=0\) and using \(\|u^{**}\|\le\sqrt2\)
gives the matching upper bound. Consequently
\[
 \operatorname{dist}\bigl(u^{**},\F(K)\bigr)=\sqrt2 .
\]

\section{The exact norm of alternating differences}\label{sec:differences}

Let \(s_0=0\) and \(x=\sum_{j=1}^m(-1)^j(s_{q_j}-s_{p_j})\), with the
indices as in \eqref{eq:exact}. On the successive integer intervals
\((p_j,q_j]\), the coordinates of \(x\) take the respective values
\(-1,+1,-1,\ldots\), and they vanish elsewhere. Choose one index
\(i_j\in(p_j,q_j]\) for each \(j\). Evaluating \eqref{eq:jamesnorm} on
the list \(i_1,\ldots,i_m\) gives
\[
 \norm{x}_J^2\ge 1+4(m-1)+1=4m-2.
\]
For the upper bound, enlarge an arbitrary index list by adjoining the
\(i_j\). Inserting a value \(v\in\{-1,1\}\) between values
\(a,b\in[-1,1]\) increases the sum of squared increments by
\[
 (v-a)^2+(b-v)^2-(b-a)^2=2(v-a)(v-b)\ge0 .
\]
This also applies at either endpoint, with zero as the outer value.
Between \(i_j\) and \(i_{j+1}\) the coordinates vary monotonically
from one extreme value to the other, including when the intervals
are adjacent. They are also monotone from the initial zero to \(i_1\)
and from \(i_m\) to the final zero. For increments of the same sign,
the sum of their squares is at most the square of their sum.
Thus the enlarged list contributes at most \(1+4(m-1)+1\).
We obtain \(\norm{x}_J=\sqrt{4m-2}\), which gives \eqref{eq:exact}
by the isometry of \(R\). This completes the proof of
Theorem~\ref{thm:example}.

The same identity holds for successive convex blocks. Let
\(E_1<E_2<\cdots\) be nonempty finite subsets of \(\{1,2,\ldots\}\),
where \(E_j<E_{j+1}\) means \(\max E_j<\min E_{j+1}\). Write
\(y_j=\sum_{n\in E_j}\lambda_{jn}s_n\) with \(\lambda_{jn}\ge0\) and
\(\sum_{n\in E_j}\lambda_{jn}=1\). Put \(E_0=\{0\}\) and \(y_0=s_0=0\).
For each distinct block index \(k\ge1\) that occurs, choose a random
index \(N_k\in E_k\) with distribution \((\lambda_{kn})_{n\in E_k}\),
independently for distinct \(k\), and set \(N_0=0\). Then
\[
 \sum_{j=1}^m(-1)^j(y_{q_j}-y_{p_j})
 =\E\sum_{j=1}^m(-1)^j(s_{N_{q_j}}-s_{N_{p_j}}).
\]
For every outcome the random intervals satisfy the index conditions
in \eqref{eq:exact}, so convexity of the norm gives the upper bound
\(\sqrt{4m-2}\). For every outcome the fixed index
\(i_j=\max E_{p_j}+1\) belongs to the \(j\)-th interval and to no other.
Thus the coordinates on the left at \(i_1,\ldots,i_m\) alternate
between \(-1\) and \(+1\), giving the matching lower bound.
In particular the upper \(c_0\) estimate fails after every such convex
blocking. Theorem~\ref{thm:type} rules out a copy of \(c_0\) anywhere
in the free space.

If \(q_j<p_{j+1}\) for \(1\le j<m\), the differences
\(v_j=\mu_{q_j}-\mu_{p_j}\) satisfy, for every \(a_1,\ldots,a_m\in\R\),
\[
 \sqrt2\Big(\sum_{j=1}^m\abs{a_j}^2\Big)^{1/2}
 \le\Big\|\sum_{j=1}^m a_jv_j\Big\|
 \le 2\Big(\sum_{j=1}^m\abs{a_j}^2\Big)^{1/2}.
\]
For the lower bound, choose one index from each interval and one from
each intervening gap. For the upper bound, discard all but one of
the selected indices in each nonempty intersection of the test list
with a block \((p_j,q_j]\). This removes only zero increments.
Each retained block index then occurs at most twice as an endpoint
of an increment. Applying
\(\abs{b-c}^2\le2\abs b^2+2\abs c^2\) to the increments gives the
estimate. Thus every sequence of successive nonempty differences has
a subsequence equivalent to the unit vector basis of \(\ell_2\), obtained
by taking every other term.

\section{Weak sequential completeness over the \texorpdfstring{\(\ell_1\)}{l1} box}
\label{sec:box}

We turn to Theorem~\ref{thm:second}. In this section \(Q\) is the box
in \eqref{eq:box}. We use the product method of Section~\ref{sec:criterion}
with a different choice of factors. The dual norm on \(\ell_1^*\)
allows us to sum the derivatives separately in each coordinate. We can
therefore leave a coordinate uncontrolled the first time it occurs.

\begin{theorem}\label{thm:box}
The space \(\F(Q)\) is weakly sequentially complete.
\end{theorem}

\begin{proof}
Let \((u_n)\) be weakly Cauchy in \(\F(Q)\). Replacing \(u_n\) by a
finitely supported element within \(1/n\) of it preserves the weak
Cauchy property and the existence and value of a weak limit. We make this
replacement. By uniform boundedness,
\[
 \Phi(f)=\lim_n\langle f,u_n\rangle,\qquad f\in\Lip_0(Q),
\]
defines an element of \(\F(Q)^{**}\). We prove that \(\Phi\in\F(Q)\).

\proofstep{A measure controlling products}
The measures \(\sigma_{u_n}\) of Lemma~\ref{lem:traffic} have bounded
mass. Since \(Q\) is compact metrizable, after passing to a subsequence
they converge weak-star in \(C(Q)^*\) to a finite positive measure
\(\lambda\). For any Lipschitz \(b:Q\to[0,1]\) and \(v\in\Lip_0(Q)\),
\begin{equation}\label{eq:control}
 |\Phi(bv)|\le \Lip(v)\int_Q b\,d\lambda+
             \|v\|_{\infty,Q}\Lip(b)\lambda(Q).
\end{equation}
Indeed, \(H=b\Lip(v)+\|v\|_{\infty,Q}\Lip(b)\) is a continuous
majorant as in Lemma~\ref{lem:traffic} by the product rule on segments.
Apply the lemma and pass to the limit with \(b\) and \(v\) fixed.

\proofstep{Continuity along smooth approximations}
Let \(\mathcal D\) consist of those elements of \(B_{\Lip_0(Q)}\)
that are restrictions of smooth functions of finitely many initial
coordinates. We claim that
\begin{equation}\label{eq:cyl}
 h_j\in\mathcal D,\quad h\in B_{\Lip_0(Q)},\quad
 \|h_j-h\|_{\infty,Q}\longrightarrow0
 \quad\Longrightarrow\quad\Phi(h_j)\longrightarrow\Phi(h).
\end{equation}
Suppose otherwise. Taking a subsequence and changing the signs of
all the functions, including \(h\), if necessary, we may suppose that
\(\Phi(h_j-h)\ge\varepsilon>0\) for all \(j\). For every \(i\),
\(|\partial_i h_j|\le1\) on \(Q\). This holds in the interior of the
corresponding finite box by the Lipschitz bound and at its boundary
by continuity. Derivatives in unused coordinates are zero. Two smooth
representatives agree on the larger of their finite boxes after
adding dummy variables, so their derivatives agree there as well.

Put \(W_j=(2^{-i/2}\partial_i h_j)_{i\ge1}\).
Then \(\|W_j\|_{L_2(\lambda;\ell_2)}^2\le\lambda(Q)\).
Pass to a weakly convergent subsequence in this Hilbert space and
apply Mazur's lemma to successive tails. Take the same finite convex
blocks of the functions \(h_j\) and relabel. Then \(W_j\) converges in
norm, and for each fixed \(i\) the sequence \((\partial_i h_j)_j\)
converges in \(L_2(\lambda)\), since
\[
 \|\partial_i h_p-\partial_i h_q\|_{L_2(\lambda)}
 \le 2^{i/2}\|W_p-W_q\|_{L_2(\lambda;\ell_2)}.
\]
The uniform convergence to \(h\), the lower bound on
\(\Phi(h_j-h)\), and membership in \(\mathcal D\) are all preserved.

\proofstep{Choice of pairs and factors}
Choose \(\eta>0\) with \(2\eta<\varepsilon/8\) and set \(m_0=0\).
At stage \(r\), put \(\chi_r=\prod_{s<r}(1-\alpha_s)\), with
\(\chi_1=1\). We choose successive pairs \(p_r<q_r<p_{r+1}\), set
\[
 v_r=h_{p_r}-h_{q_r},\qquad
 \alpha_r=\tfrac12\max_{1\le i\le m_{r-1}}|\partial_i v_r|,
 \qquad g_r=\chi_r v_r,
\]
and choose \(m_r>m_{r-1}\) so that \(v_r\) depends only on the first
\(m_r\) coordinates. The empty maximum is zero. All \(\alpha_r\) and
\(\chi_r\) are Lipschitz, since the second derivatives of the smooth
functions are bounded on the corresponding finite boxes. Also
\(0\le\alpha_r,\chi_r\le1\). We require
\begin{equation}\label{eq:box-selection}
 \int_Q\alpha_r\,d\lambda\le\eta 2^{-r},\qquad
 \Lip(\chi_r)\|v_r\|_{\infty,Q}\le 2^{-r},\qquad
 \langle g_r,u_{n_r}\rangle>\varepsilon/2
\end{equation}
for suitable indices \(n_r\).

At this stage \(\chi_r\) and \(m_{r-1}\) are already fixed. The first
two inequalities hold for all sufficiently large \(p_r,q_r\) because
\[
 \int_Q\alpha_r\,d\lambda\le
 \tfrac12\sqrt{\lambda(Q)}
 \sum_{i=1}^{m_{r-1}}\|\partial_i h_{p_r}-\partial_i h_{q_r}\|_{L_2(\lambda)}
\]
and \(h_j\to h\) uniformly. Also
\(\int_Q(1-\chi_r)\,d\lambda\le\sum_{s<r}\int_Q\alpha_s\,d\lambda
\le\eta\). First choose \(p_r\) so large that in addition
\(\|h_{p_r}-h\|_{\infty,Q}\Lip(\chi_r)\lambda(Q)<\varepsilon/8\).
Applying \eqref{eq:control} with \(b=1-\chi_r\) gives
\[
 \Phi\big(\chi_r(h_{p_r}-h)\big)
 \ge\varepsilon-2\eta-\varepsilon/8>3\varepsilon/4 .
\]
Next choose \(n_r\) with
\(\langle\chi_r(h_{p_r}-h),u_{n_r}\rangle>5\varepsilon/8\).
Finally choose \(q_r>p_r\) so large that
\(\abs{\langle\chi_r(h_{q_r}-h),u_{n_r}\rangle}<\varepsilon/8\).
Here uniform convergence suffices because \(u_{n_r}\) is now fixed and
finitely supported. This proves \eqref{eq:box-selection}.

\proofstep{Summation in each coordinate}
Fix \(i\) and let \(s\) be the least index such that \(i\le m_s\).
For \(r<s\), \(\partial_i v_r=0\), and for \(r=s\) its absolute value
is at most \(2\). For \(r>s\),
\[
 \chi_r|\partial_i v_r|\le2\chi_r\alpha_r
      =2(\chi_r-\chi_{r+1}).
\]
It follows that
\begin{equation}\label{eq:coordinate}
 \sup_{z\in Q}\sup_{i\ge1}\sum_{r\ge1}\chi_r(z)|\partial_i v_r(z)|
 \le4.
\end{equation}
On the segment \(z(t)=x+t(y-x)\) in \(Q\) all factors are absolutely
continuous. For each \(N\), the product rule, \eqref{eq:box-selection}
and \eqref{eq:coordinate} give, almost everywhere,
\[
 \begin{aligned}
 \sum_{r=1}^N |(g_r\circ z)'(t)|
 &\le\sum_{i=1}^{m_N}|y_i-x_i|\sum_{r=1}^N
       \chi_r(z(t))|\partial_i v_r(z(t))|\\
 &\quad+\|y-x\|_1\sum_{r=1}^N\Lip(\chi_r)\|v_r\|_{\infty,Q}
 \le5\|y-x\|_1 .
 \end{aligned}
\]
Here \(v_r\) depends only on the first \(m_N\) coordinates when
\(r\le N\). Integrating and then letting \(N\to\infty\) proves
\eqref{eq:metric-wuc} with \(C=5\).
The last inequality in \eqref{eq:box-selection} contradicts
\eqref{eq:wc-vanish}, which proves \eqref{eq:cyl}.

\proofstep{Identification of the limit}
The set \(\mathcal D\) is uniformly dense in \(B_{\Lip_0(Q)}\).
Truncating all coordinates after the \(m\)-th changes the value of a
function in this ball by at most \(2^{-m}\). Apply Lemma~\ref{lem:smooth}
in \(\ell_1^m\) to the restriction to the truncated box and compose
with the coordinate projection.

If \(f_j\in B_{\Lip_0(Q)}\) and \(\|f_j\|_{\infty,Q}\to0\), use
\eqref{eq:cyl} separately for each \(f_j\) to find \(b_j\in\mathcal D\)
with
\[
 \|b_j-f_j\|_{\infty,Q}<1/j,\qquad
 |\Phi(b_j)-\Phi(f_j)|<1/j.
\]
Another application of \eqref{eq:cyl}, now to \(b_j\to0\), gives
\(\Phi(f_j)\to0\). Consequently for every \(\tau>0\) there is a
\(\rho>0\) such that \(|\Phi(f)|\le\tau\) whenever
\(f\in B_{\Lip_0(Q)}\) and \(\|f\|_{\infty,Q}\le\rho\).
Choose a finite \(\rho\)-net \(S\subset Q\) containing zero.
On the subspace of functions vanishing on \(S\), the restriction of
\(\Phi\) has norm at most \(\tau\). Extend this restriction by
Hahn--Banach to \(\Psi\) of norm at most \(\tau\) on \(\Lip_0(Q)\).
Then \(\Phi-\Psi\) factors through restriction to \(S\) and belongs
to the span of \(\{\delta(x):x\in S\}\). Hence
\(\operatorname{dist}(\Phi,\F(Q))\le\tau\). Since \(\F(Q)\) is closed
and \(\tau\) is arbitrary, \(\Phi\in\F(Q)\), as required.
\end{proof}

\section{Finite restrictions on simultaneous Lipschitz extensions}
\label{sec:extensions}

We first construct a compact extension of a subset of \(Q\) on which a
diagonal estimate holds for all Lipschitz maps into finite-dimensional
\(\ell_1\) spaces. The formulation below applies both to the whole box
and to a Cantor subset of it.

Let \(\Omega=\{-1,1\}^{\N}\) with the product topology,
\(E=C(\Omega)\), and \(\rho_i(\omega)=\omega_i\). The map
\[
 \iota:\ell_1\longrightarrow E,\qquad \iota(x)=\sum_i x_i\rho_i
\]
is a linear isometry since the signs can be chosen independently.
Write \(E_n\) for the subspace of functions depending only on the first
\(n\) signs. It is isometric to \(\ell_\infty^{2^n}\) and contains
\(\rho_1,\ldots,\rho_n\).

\begin{lemma}\label{lem:matrix}
Every linear contraction \(T:E_n\to\ell_1^n\) satisfies
\[
 \left(\sum_{i=1}^n |(T\rho_i)_i|^2\right)^{1/2}\le\sqrt3 .
\]
\end{lemma}
\begin{proof}
Index the columns \(b_s\in\ell_1^n\) of \(T\) by
\(s\in\{-1,1\}^n\). Then \(T\rho_i=\sum_s s_i b_s\).
For independent uniform signs \(\epsilon_i\) and \(c\in\R^n\), put
\(Z=\sum_i\epsilon_i c_i\). We have
\[
 \E Z^2=\|c\|_2^2,\qquad
 \E Z^4=3\|c\|_2^4-2\sum_i c_i^4\le3\|c\|_2^4.
\]
The inequality \(\|Z\|_2\le\|Z\|_1^{1/3}\|Z\|_4^{2/3}\) gives
\(\|c\|_2\le\sqrt3\,\E|Z|\). Applying this to each column yields
\[
 \begin{aligned}
 \left\|\big((T\rho_i)_i\big)_{i=1}^n\right\|_2
 &=\left\|\sum_s \big(s_i(b_s)_i\big)_{i=1}^n\right\|_2
 \le\sum_s\|b_s\|_2\\
 &\le\sqrt3\,\E\sum_s\left|\sum_i\epsilon_i(b_s)_i\right|
 =\sqrt3\,\E\|T^*\epsilon\|_1\le\sqrt3 ,
 \end{aligned}
\]
since \(\|\epsilon\|_\infty=1\).
\end{proof}

\begin{lemma}\label{lem:extension}
Let \(0\in A\subset Q\) be compact, let \(P\) be a Borel probability
measure on \(A\), and let \((\xi_i)_{i\ge1}\subset\F(A)\).
Suppose that for each \(i\ge1\) we have
\begin{equation}\label{eq:derivative}
 \langle g,\xi_i\rangle=\int_A\partial_i g(x)\,dP(x)
\end{equation}
for every Lipschitz \(g:\ell_1\to\R\) whose directional derivative
\(\partial_i g\) along \(e_i\) exists everywhere and is continuous.
Only the derivative in this one direction is required for index \(i\).
Then \(A\) admits an isometric inclusion into a compact metric space
\(L\) such that \(L\setminus A\) is finite outside every neighborhood
of \(A\) and
\begin{equation}\label{eq:general-diag}
 \left(\sum_{i=1}^n|\langle F_i,\xi_i\rangle|^2\right)^{1/2}
 \le 2\Lip(F)
 \qquad(F:L\to\ell_1^n,\ n\ge1)
\end{equation}
for every Lipschitz \(F=(F_i)_{i=1}^n\).
\end{lemma}
\begin{proof}
Identify \(A\) with \(\iota(A)\) when viewing it in \(E\). Fix \(n\)
and form the compact set \(D_n=\iota(A)+2^{-n}B_{E_n}\).
We first prove the estimate with \(\sqrt3\) in place of \(2\) on \(D_n\).

Let \(F:D_n\to\ell_1^n\) be \(1\)-Lipschitz. Extend each scalar coordinate
to a \(1\)-Lipschitz function \(\widetilde F_i\) on \(E\) by McShane's
theorem. The vector of extensions need not be contractive on \(E\).
For \(0<t<2^{-n}\), choose a smooth probability density \(\kappa_t\)
on \(E_n\) supported in \(tB_{E_n}\), and set
\[
 F_{t,i}(y)=\int_{E_n}\widetilde F_i(y+z)\kappa_t(z)\,dz,\qquad
 F_t=(F_{t,i})_{i=1}^n .
\]
Each \(F_{t,i}\) is \(1\)-Lipschitz on \(E\), smooth along \(E_n\),
and its derivative in the \(E_n\) directions is continuous on \(E\).
Indeed, a change of variables followed by differentiation of the
kernel gives
\[
 D_{E_n}F_{t,i}(y)[v]=
 -\int_{E_n}\widetilde F_i(y+z)D\kappa_t(z)[v]\,dz \qquad (v\in E_n).
\]
As a function of \(y\in E\), this derivative with values in \(E_n^*\)
is Lipschitz with constant at most
\(\int_{E_n}\|D\kappa_t(z)\|\,dz\).

For \(y\in\iota(A)\), \(v\in E_n\) and \(\|v\|<2^{-n}-t\), both
\(y+z\) and \(y+v+z\) belong to \(D_n\) on the support of the kernel.
Thus \(\|F_t(y+v)-F_t(y)\|_1\le\|v\|\), by the original Lipschitz
bound on \(F\). Dividing along each direction in \(E_n\) and taking
the limit gives \(\|D_{E_n}F_t(y)\|\le1\) on \(\iota(A)\). Consequently
\[
 T_t=\int_A D_{E_n}F_t(\iota x)\,dP(x): E_n\longrightarrow\ell_1^n
\]
is a linear contraction. For \(i\le n\), the vector \(\iota(e_i)=\rho_i\)
lies in \(E_n\), so \(F_{t,i}\circ\iota\) satisfies the derivative
hypothesis for index \(i\) on all of \(\ell_1\). Hence \eqref{eq:derivative}
gives
\[
 (T_t\rho_i)_i
 =\int_A\partial_i(F_{t,i}\circ\iota)(x)\,dP(x)
 =\langle F_{t,i}\circ\iota,\xi_i\rangle\qquad (i\le n).
\]
By Lemma~\ref{lem:matrix} the Euclidean norm of this diagonal is at most
\(\sqrt3\). As \(t\downarrow0\), the functions \(F_{t,i}\) converge
uniformly to \(F_i\) on \(\iota(A)\) and their Lipschitz constants there
are bounded by one. The pairings therefore converge, first on finite
linear combinations of point evaluations and then on \(\F(A)\) by
density. This gives the desired estimate on \(D_n\).

\proofstep{Reduction to finitely many points}
There is a finite \(H_n\subset D_n\) such that the same estimate with
constant \(2\) holds for every \(1\)-Lipschitz map
\(\iota(A)\cup H_n\to\ell_1^n\). To see this, take increasing finite
sets \(H_{n,k}\) with dense union in \(D_n\). If none sufficed, for each
\(k\) there would be a \(1\)-Lipschitz map on \(\iota(A)\cup H_{n,k}\)
whose diagonal has Euclidean norm greater than \(2\). Subtract the value
at zero from each map. The maps are now uniformly bounded. Since the
target is finite dimensional, Arzel\`a--Ascoli and a diagonal selection
give a subsequence converging uniformly on \(\iota(A)\) and pointwise
on \(\bigcup_k H_{n,k}\). Each point in this union belongs to all
sufficiently late domains. The limit extends by continuity to a
\(1\)-Lipschitz map on \(D_n\). Its diagonal has norm at least \(2\),
by the same density argument as above. This contradicts the bound
\(\sqrt3\) on \(D_n\).

Set \(L=\iota(A)\cup\bigcup_{n\ge1}H_n\) with the metric inherited
from \(E\). Each \(H_n\) is finite and lies within distance \(2^{-n}\)
of \(\iota(A)\). Every sequence in \(L\) has a subsequence contained
in \(\iota(A)\) or in a single \(H_n\), or a subsequence with distances
to \(\iota(A)\) tending to zero. Compactness of \(\iota(A)\) yields a
convergent subsequence in each case. Every neighborhood of \(\iota(A)\)
in \(L\) contains a uniform positive-radius neighborhood and hence
contains all but finitely many \(H_n\). Restriction to \(\iota(A)\cup H_n\)
and scaling give \eqref{eq:general-diag}.
\end{proof}

\section{A weakly sequentially complete free space without
\texorpdfstring{\((V^*)\)}{(V*)}}\label{sec:second}

\begin{lemma}\label{lem:schur}
Let \(A\) be a closed subset of a compact metric space \(L\), with
\(0\in A\). Suppose that for every \(a>0\) the set
\(D(a)=\{x\in L:d(x,A)\ge a\}\) is finite. Then \(\F(L)/\F(A)\) has
the Schur property. In particular, if \(\F(A)\) is WSC, so is \(\F(L)\).
\end{lemma}
\begin{proof}
Let \(Z=\F(L)/\F(A)\) and write \(q\) for the quotient map.
The dual \(Z^*\) identifies with the Lipschitz functions on \(L\)
vanishing on \(A\). Put \(d_A(x)=d(x,A)\). Each \(x\notin A\)
is isolated, as follows by considering \(D(d_A(x)/2)\).
Thus \(\mathbf1_{\{x\}}\in Z^*\), and for any finite
\(D\subset L\setminus A\) the formula
\[
 P_D w=\sum_{x\in D}\langle\mathbf1_{\{x\}},w\rangle\,q\delta(x)
\]
defines a bounded finite-rank projection.

If \(Z\) fails the Schur property, choose weakly null \(w_n\in Z\)
with \(\|w_n\|\ge c>0\). We can find a subsequence and vectors
\(v_j\in\operatorname{span}\{q\delta(x):x\in S_j\}\) for finite
\(S_j\subset L\setminus A\) such that
\[
 \|w_{n_j}-v_j\|<c/10,\qquad
 \max_{x\in S_{j+1}}d_A(x)<\tfrac13\min_{x\in S_j}d_A(x).
\]
The first vector is obtained by density. Given \(S_j\), take
\(a=\frac13\min_{x\in S_j}d_A(x)\). Since \(P_{D(a)}w_n\to0\) in norm,
choose \(n_{j+1}>n_j\) with \(\|P_{D(a)}w_{n_{j+1}}\|<c/20\).
Approximate \((I-P_{D(a)})w_{n_{j+1}}\) within \(c/20\) by a finite
sum outside \(D(a)\), using the image under \(I-P_{D(a)}\) of the
dense linear span of the \(q\delta(x)\).

Take \(b_j\in B_{Z^*}\) with \(\langle b_j,v_j\rangle=\|v_j\|\).
Define \(b=0\) on \(A\) and \(b=b_j\) on \(S_j\). If \(x,y\) belong
to different \(S_j\)'s and \(r=d_A(x)\ge s=d_A(y)\), then
\(s\le r/3\). Hence
\[
 |b(x)-b(y)|\le r+s\le2(r-s)\le2d(x,y).
\]
On each \(S_j\cup A\) the function is \(1\)-Lipschitz. By scalar
extension we obtain \(b\in2B_{Z^*}\) with
\(\langle b,w_{n_j}\rangle\ge\|v_j\|-2c/10\ge7c/10\),
a contradiction.

Finally let \((z_n)\) be weakly Cauchy in \(\F(L)\). Differences of
any two subsequences of \((qz_n)\) are weakly null and therefore norm
null by the Schur property just proved. Thus \((qz_n)\) is norm Cauchy
in the Banach space \(Z\). Lift its limit to \(z\in\F(L)\).
Since \(\operatorname{dist}(z_n-z,\F(A))\to0\),
there are \(y_n\in\F(A)\) with \(\|z_n-z-y_n\|\to0\).
By Hahn--Banach, \((y_n)\) is weakly Cauchy in \(\F(A)\). If \(\F(A)\)
is WSC, convergence of \((y_n)\) in the weak topology yields weak
convergence of \((z_n)\).
\end{proof}

\begin{lemma}\label{lem:witness}
Suppose that \(A,P,(\xi_i)\) satisfy the hypotheses of
Lemma~\ref{lem:extension} and that \((\xi_i)\) is isometrically
equivalent to the unit vector basis of \(\ell_1\). For the resulting
compact space \(L\), the space \(\F(L)\) is WSC and
\(\Gamma=\{\xi_i:i\ge1\}\) is a \((V^*)\)-set in \(\F(L)\) which
is not relatively weakly compact.
\end{lemma}
\begin{proof}
The space \(\F(A)\) is a closed subspace of \(\F(Q)\) and is WSC by
Theorem~\ref{thm:box}. Apply Lemma~\ref{lem:schur} to obtain WSC of
\(\F(L)\). The closed span of the \(\xi_i\) is isometric to \(\ell_1\)
in \(\F(L)\), so this sequence has no weakly convergent subsequence.
By Eberlein--\v Smulian, \(\Gamma\) is not relatively weakly compact.

Let \(\sum_j f_j\) be WUC in \(\Lip_0(L)\) with constant \(C\) in
\eqref{eq:metric-wuc}. If \(\sup_i|\langle f_j,\xi_i\rangle|\) fails
to tend to zero, choose \(\delta>0\) such that this supremum exceeds
\(2\delta\) for infinitely many \(j\). For each fixed \(i\) the series
\(\sum_j|\langle f_j,\xi_i\rangle|\) converges. Thus for any prescribed
finite initial segment of \(i\)'s all those pairings have absolute value
less than \(\delta\) for large \(j\). Recursively we obtain strictly
increasing sequences \((j_k)\), \((i_k)\) with
\(|\langle f_{j_k},\xi_{i_k}\rangle|\ge\delta\).
Given \(N\), set \(n=i_N\). Define \(F:L\to\ell_1^n\) by
\(F_{i_k}=f_{j_k}\) for \(1\le k\le N\), with all other coordinates
zero. By \eqref{eq:metric-wuc}, \(\Lip(F)\le C\). Now
\eqref{eq:general-diag} gives
\[
 \delta\sqrt N
 \le\left(\sum_{i=1}^n|\langle F_i,\xi_i\rangle|^2\right)^{1/2}
 \le2C ,
\]
which is impossible for arbitrarily large \(N\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
Take \(A=Q\), let \(a_i=2^{-i}\), and let \(P\) be the product of
the normalized Lebesgue measures on \([0,a_i]\). For \(x\in Q\)
write \(x^{i,t}\) for the point obtained by replacing \(x_i\) by \(t\).
Put
\[
 \nu_i=\frac1{a_i}\int_Q
 \big(\delta(x^{i,a_i})-\delta(x^{i,0})\big)\,dP(x).
\]
The continuous integrand defines a Bochner integral. The normalized
differences have norm one and the barycenter map \(\beta:\F(Q)\to\ell_1\)
sends \(\nu_i\) to \(e_i\). Hence \(\|\sum c_i\nu_i\|=\sum|c_i|\)
for every finite scalar family. Integrating first in \(x_i\), the
fundamental theorem of calculus gives \eqref{eq:derivative}.
Lemmas~\ref{lem:extension}, \ref{lem:schur} and \ref{lem:witness},
with \(M=L\), prove all the assertions.
\end{proof}

\begin{corollary}\label{cor:quant}
For \(1\le i_1<\cdots<i_N\), every family \(f_k\in\Lip_0(M)\) satisfying
\(\langle f_k,\nu_{i_k}\rangle=1\) obeys
\[
 \max_{\epsilon_k=\pm1}
 \left\|\sum_{k=1}^N\epsilon_k f_k\right\|_{\Lip}
 \ge\frac{\sqrt N}{2}.
\]
No subsequence of \((\nu_i)\) spans a complemented subspace of \(\F(M)\).
\end{corollary}
\begin{proof}
Insert the \(f_k\) in rows \(i_k\) as in Lemma~\ref{lem:witness}.
The Lipschitz constant of the resulting map is exactly the maximum
on the left, by choosing signs for each pair of points. Apply
\eqref{eq:diag}. If a bounded projection onto the closed span of a
subsequence existed, composing it with the coefficient map into
\(\ell_1\) would give such families for all \(N\) with the maxima
bounded by the projection norm.
\end{proof}

On \(Q\) itself, \(k_i(x)=x_i\) satisfies
\(\sum_i|k_i(x)-k_i(y)|=\|x-y\|_1\) and
\(\langle k_i,\nu_j\rangle=\delta_{ij}\). Thus \(\{\nu_i:i\ge1\}\)
is not a \((V^*)\)-set in \(\F(Q)\). Corollary~\ref{cor:quant} quantifies
the obstruction to extending these tests simultaneously to \(M\).

\section{Two counterexamples on Cantor spaces}\label{sec:cantor}

\begin{corollary}\label{cor:cantor}
There are two compatible metrics on the Cantor space for which the
corresponding free spaces have the following respective properties.
\begin{enumerate}
\item The first contains no isomorphic copy of \(c_0\) and is not WSC.
\item The second is WSC and fails property \((V^*)\).
\end{enumerate}
\end{corollary}

\subsection{Excluding \texorpdfstring{\(c_0\)}{c0} without weak sequential completeness}

For the general construction of a Cantor compactum
whose free space admits a \((1+\varepsilon)\)-isomorphic lifting of a
given separable Banach space, see H\'ajek, Lancien, and Perneck\'a
\cite[Theorem~2.1]{HLP}. In the present example the lifting is isometric.

Let \(D\subset[0,1]\) be the Smith--Volterra--Cantor set obtained by
removing from each remaining interval at stage \(n\) the middle open
interval of length \(4^{-n}\). Set \(d=\abs{D}=1/2\),
\(\nu=d^{-1}\mathbf 1_D\,dt\), and \(K_D=\{x(t):t\in D^{\N}\}\), with
\(x(t)=\sum_i2^{-i}t_i e_i\) as in Section~\ref{sec:james}.
The parameter map is continuous and injective, hence a homeomorphism
of \(D^{\N}\) onto \(K_D\). In particular, \(K_D\) is a Cantor space.
The isometric inclusion \(\F(K_D)\hookrightarrow\F(K)\) gives
\(c_0\not\hookrightarrow\F(K_D)\).

Fix \(i\) and all parameters other than the \(i\)-th, and write
\(x_v=x_{-i}+r_i v e_i\). Let \(\mathcal I\) be the collection of
components of \([0,1]\setminus D\) and let \(\nu_{-i}\) denote product
measure with marginal \(\nu\) in each of the remaining coordinates.
Define in \(\F(K_D)\)
\begin{equation}
 Ue_i=\frac{1}{r_i d}\int_{D^{\N\setminus\{i\}}}\!
 \left(\delta(x_1)-\delta(x_0)
       -\sum_{(a,b)\in\mathcal I}\big[\delta(x_b)-\delta(x_a)\big]\right)
       \,d\nu_{-i}(t).
 \label{eq:cantor}
\end{equation}
All evaluation points belong to \(K_D\). The series over the gaps
converges uniformly in norm, since the sum of the norms of its terms is
\[
 r_i\norm{e_i}_J\sum_{(a,b)\in\mathcal I}(b-a)
 =r_i\norm{e_i}_J(1-d).
\]
Its sum is continuous in the remaining parameters, so the Bochner
integral is well defined.

For a smooth cylindrical function \(g:J\to\R\) with \(g(0)=0\),
the restriction to \(K_D\) is Lipschitz since \(Dg\) is bounded on
the compact convex set \(K\). The pairing with the expression in
parentheses is the integral of \(r_iDg(x_v)[e_i]\) over \(v\in D\)
with respect to Lebesgue measure. Indeed, apply the fundamental theorem
of calculus on \([0,1]\) and subtract the integrals over the gaps.
Extending \(U\) linearly, Fubini's theorem therefore gives, for every
finite sum \(a=\sum_i a_i e_i\),
\[
 \langle g,Ua\rangle
 =\int_{D^{\N}}Dg(x(t))[a]\,d\nu^{\otimes\N}(t).
\]
For \(\Lip(g)\le1\), the absolute value is at most \(\norm{a}_J\).
By Lemma~\ref{lem:smooth}, every \(f\in B_{\Lip_0(K_D)}\) can be
approximated uniformly on \(K_D\) by such functions \(g_l\).
To pass to \(Ua\), fix a finitely supported \(v\in\F(K_D)\). Then
\[
 |\langle g_l-f,Ua\rangle|
 \le 2\|Ua-v\|+|\langle g_l-f,v\rangle|.
\]
The last term tends to zero, as it involves finitely many evaluations.
By density the first term can be made arbitrarily small. This proves
\(\|Ua\|\le\|a\|_J\).
Applying the barycenter map to \eqref{eq:cantor} gives \(\beta Ue_i=e_i\),
since the total length remaining after removal of the gaps is \(d\).
Consequently \(U\) extends to a linear isometry \(J\to\F(K_D)\),
and \(U\beta\) projects \(\F(K_D)\) contractively onto \(U(J)\).
As in Section~\ref{sec:james}, \((Us_n)\) is weakly Cauchy, has no weak
limit, and satisfies \eqref{eq:exact}.

\subsection{Weak sequential completeness without property
\texorpdfstring{\((V^*)\)}{(V*)}}

Replace the coordinate vectors of \(J\) in the definition of \(K_D\)
by the unit vectors of \(\ell_1\) and denote the resulting compact
subset of \(Q\) by \(A\). It is again homeomorphic to \(D^{\N}\).
Let \(P\) be the image of \(\nu^{\otimes\N}\) under the corresponding
parameter map. Define \(\xi_i\in\F(A)\) by the right-hand side of
\eqref{eq:cantor} in these new coordinates. The same norm convergence
and barycenter arguments apply. More explicitly, the normalized gap
integral satisfies
\[
 \langle g,\xi_i\rangle
   = \int_A\partial_i g(x)\,dP(x).
\]
Indeed, along the \(i\)-th coordinate the derivative with respect to
\(v\) is \(r_i\partial_i g(x_v)\). Subtracting the integrals over the
gaps from the integral over \([0,1]\) and dividing by \(r_i d\) yields
the average with respect to \(\nu\). This argument applies to every
\(g\) in the hypothesis of Lemma~\ref{lem:extension}. In particular,
for smooth cylindrical \(g\) with \(\Lip(g)\le1\) the pairing with
\(\xi_i\) has absolute value at most one. By Lemma~\ref{lem:smooth}
and finite support approximation as above, \(\|\xi_i\|\le1\).
Since \(\beta\xi_i=e_i\), the sequence is isometrically equivalent
to the unit vector basis of \(\ell_1\).

Lemmas~\ref{lem:extension} and~\ref{lem:witness} give a compact extension
\(L\) of \(A\) for which \(\F(L)\) is WSC and fails \((V^*)\).
We make each isolated point of \(L\) a limit point by adjoining a
small Cantor set, keeping \(L\) as a subspace.

Let \(C\) be the middle-thirds Cantor set in \([0,1]\). For
\(x\in L\setminus A\) put
\(b_x=\frac12\operatorname{dist}(x,L\setminus\{x\})>0\) and
\(C_x=b_x C\). For \(x\in A\) put \(b_x=0\) and \(C_x=\{0\}\).
Equip
\[
 \widehat L=\{(x,t):x\in L,\ t\in C_x\}
\]
with the maximum metric and base point \((0,0)\). This set is compact.
Indeed, if the first coordinates of a sequence are distinct, a
subsequence converges in \(L\) and the diameters of its fibers tend
to zero. This follows from total boundedness since there are only
finitely many \(x\) with \(b_x\ge\varepsilon\) for each \(\varepsilon>0\).
The case of a constant first coordinate is immediate. No point of
\(\widehat L\) is isolated, since \(A\) and all the nontrivial fibers
are perfect. The space \(L\) is totally disconnected because \(A\)
is totally disconnected and each point of \(L\setminus A\) is isolated.
Every connected subset of \(\widehat L\) therefore projects to a single
point of \(L\) and is contained in one totally disconnected fiber.
The characterization of the Cantor space as a nonempty compact
metrizable perfect totally disconnected space applies to \(\widehat L\).

We have an isomorphism
\begin{equation}\label{eq:fibers}
 \F(\widehat L)\simeq\F(L)\oplus_1
 \left(\bigoplus_{x\in L\setminus A}\F(C_x)\right)_{\ell_1}.
\end{equation}
In fact, send \(\delta(x,t)\) to \((\delta(x),\delta_{C_x}(t))\),
where the second entry lies in the \(x\)-th summand and is interpreted
as zero for \(x\in A\). On each fiber the map on points is isometric.
For \(x\ne y\), its increment has norm
\(d(x,y)+t+s\le2d(x,y)\), since \(t\le d(x,y)/2\) and
\(s\le d(x,y)/2\) for \(t\in C_x\), \(s\in C_y\).
Thus it linearizes to an operator of norm at most two. Conversely, send
\(\delta(x)\) to \(\delta(x,0)\) and each \(\delta_{C_x}(t)\) to
\(\delta(x,t)-\delta(x,0)\). These contractions on the summands
induce a contraction on the \(\ell_1\)-sum, inverse to the first map
on the generating evaluations.

For completeness, \(\F(C_x)\) for \(x\notin A\) is isometric to
\(\ell_1(\mathcal G_x)\), where \(\mathcal G_x\) consists of the gaps
of \(C_x\) in \([0,b_x]\). The map
\[
 t\longmapsto (|I|\mathbf1_{\{\sup I\le t\}})_{I\in\mathcal G_x}
\]
is isometric since \(C_x\) has Lebesgue measure zero. Its linearization
is a contraction. Write a finitely supported vector as
\(\sum_{j=1}^m c_j(\delta(t_j)-\delta(t_{j-1}))\), where
\(0=t_0<t_1<\cdots<t_m\) are in \(C_x\). The images of the increments
have disjoint supports, so the norm of the image is
\(\sum_j|c_j|(t_j-t_{j-1})\), which bounds the norm of the original
vector from above. Thus the linearization is an isometry. Differences
of the two endpoint evaluations of each gap yield multiples of all
unit vectors, proving surjectivity.

The second summand in \eqref{eq:fibers} is therefore an \(\ell_1\)
space. Both summands are WSC, so \(\F(\widehat L)\) is WSC.
Finally, every WUC series on \(\widehat L\) restricts to a WUC series
on \(L\times\{0\}\). The isometric image of \(\{\xi_i:i\ge1\}\) is
still a \((V^*)\)-set and still spans an isometric copy of \(\ell_1\)
with these vectors as its unit vector basis. This proves failure of
\((V^*)\) and proves Corollary~\ref{cor:cantor}.

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.2
in response to a request to solve the problem and a series of
follow-up prompts. It has so far undergone almost no human revision, and the mathematical arguments have not been subjected to systematic independent verification.

\end{document}